\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[margin=29mm,top=29mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz,capt-of}
\usetikzlibrary{decorations.pathreplacing}
\definecolor{inkblue}{RGB}{30,69,99}
\definecolor{inkrust}{RGB}{142,64,24}
\definecolor{paleblue}{RGB}{227,239,246}
\definecolor{palerust}{RGB}{251,237,220}
\usepackage[bookmarksnumbered,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,pdfauthor={Chengxi Yang},pdftitle={Rainbow matchings in lower shadows}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathbb E}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ind}{\mathbf 1}

\allowdisplaybreaks[2]
\title[Rainbow matchings in lower shadows]{Rainbow matchings in lower shadows}
\author{Chengxi Yang}
\address{University of Science and Technology of China, Hefei, China}
\date{}
\AddToHook{cmd/@settitle/before}{\global\topskip=12pt\relax}
\begin{document}
\begin{abstract}
How many $s$-cliques in each of $k$ $r$-uniform hypergraphs on the
same $d$ vertices force a matching with one edge from each hypergraph?
For $s=r$ this is the rainbow Erd\H os matching problem. Equivalently,
how large can the smallest of $k$ families of $s$-sets be if their
$r$-shadows admit no rainbow matching?
For $k\ge3$, $1\le r\le s$ and $d\ge\max\{s,Ckr\}$, with $C$ absolute,
we prove that allowing different families gives the same maximum
as taking $k$ copies of one family.
For each $1\le h\le r$, take all $s$-sets meeting a fixed
$(kh-1)$-set in at least $s-r+h$ points. The largest of these
families gives the maximum. At a positive maximum the
$k$ families of $s$-sets coincide, with a common index and a common
core even if several indices tie.
For $s<2r$ this proves the bound conjectured by Kong, Qiao and Sen
in the stated range of $d$.
\end{abstract}
\maketitle

\section{Introduction}

The Erd\H os matching problem asks how many edges an $r$-uniform
hypergraph can have without containing $k$ disjoint edges.
In the rainbow version we have $k$ hypergraphs on the same vertex set,
one of each colour. Does exceeding the bound for a single hypergraph in every
colour force $k$ disjoint edges, one of each colour?
Aharoni and Howard~\cite[Conjecture~1.7 of the preprint]{AH}
posed this question, and Huang, Loh and Sudakov~\cite[Conjecture~1.3]{HLS}
proposed an explicit threshold.

We ask the same question for the number of $s$-cliques.
An $s$-clique is an $s$-set all of whose $r$-subsets are edges.
For $s=r$ we are counting edges. For $s>r$, a single clique
offers a choice of edges for the matching. This leads to a formulation
in terms of lower shadows.

Let $k\ge3$, $0\le t<s$, $r=s-t$ and $d\ge\max\{s,kr\}$.
Write $[v]=\{1,\ldots,v\}$ and $[0]=\varnothing$.
The \emph{$r$-shadow} of $\F\subseteq\binom{[d]}s$ is
\[
  \partial_r\F=\{E\in\tbinom{[d]}r:E\subseteq S
                                  \text{ for some }S\in\F\}.
\]
We call the shadows of $\F_1,\ldots,\F_k\subseteq\binom{[d]}s$
\emph{cross-dependent} if there are no pairwise disjoint
$E_i\in\partial_r\F_i$, $i\in[k]$. The families may coincide,
and the $s$-sets witnessing the edges need not be distinct.
Every member of $\F_i$ is an $s$-clique in $\partial_r\F_i$.
Conversely, the shadow of all $s$-cliques in an $r$-graph is contained
in that graph. Thus maximizing the minimum family size under
cross-dependence gives exactly the corresponding maximum for clique counts.

Write $R(d)$ for the maximum of $\min_{i\in[k]}|\F_i|$ over such
cross-dependent systems, and $M(d)$ for the maximum of
$|\F|$ when $\partial_r\F$ has no matching of size $k$.
Taking $k$ copies of $\F$ gives $M(d)\le R(d)$.
The reverse inequality cannot be deduced simply by finding a matching
in each colour. For $k=3$ and $s=r=2$, take the two
alternating perfect matchings of a six-cycle. Use one for both of
the first two colours and the other for the third. Each colour has a matching of size three,
yet each edge of the third colour is disjoint from only one edge
of the first matching, so there is no rainbow matching.

For $1\le h\le r$ and a core $U\subseteq[d]$ of size $kh-1$, put
\[
 \B_h(U)=\{S\in\tbinom{[d]}s:|S\cap U|\ge t+h\},\qquad
 B_h=\B_h([kh-1]),\qquad B_*=\max_{1\le h\le r}|B_h|.
\]
Deleting $t$ points from a member of $\B_h(U)$ leaves at least $h$ points of $U$.
Thus $k$ disjoint shadow edges would require $kh$ points of $U$,
so $B_*\le M(d)$. Kong, Qiao and Sen~\cite[Conjecture~17]{KQS}
proposed these families for the single-family problem.
Even if $R(d)=M(d)=B_*$, one could still ask whether extremal colours
can use different cores or different maximizing indices.
We settle both questions once $d$ is a sufficiently large constant
multiple of the $kr$ vertices needed for a matching.

\begin{theorem}\label{main}
There is an absolute constant $C$ such that for all $k\ge3$,
$0\le t<s$, $r=s-t$ and $d\ge\max\{s,Ckr\}$,
\[
 R(d)=M(d)=B_*=
 \max_{1\le h\le r}\ \sum_{\ell=0}^{r-h}
          \binom{kh-1}{s-\ell}\binom{d-kh+1}{\ell}.
\]
If $B_*>0$, a system with cross-dependent shadows attains $R(d)$
if and only if there are a maximizing $h$ and a single
$U\in\binom{[d]}{kh-1}$ such that
\[
                        \F_1=\cdots=\F_k=\B_h(U).
\]
In this positive case the extremal single families are precisely
these $\B_h(U)$.
\end{theorem}

Here $\ell$ counts points outside $U$, and $\binom nq=0$ for
$q<0$ or $q>n$. Even in a tie the colours must agree at a positive
maximum. The point degrees recover both parameters.
Pairing sets under the transposition of $x\in U$ and $y\notin U$ gives
\[
 \deg_{\B_h(U)}(x)-\deg_{\B_h(U)}(y)
 =\binom{kh-2}{t+h-1}\binom{d-kh}{r-h}>0.
\]
Thus the points of maximum degree determine $U$, and its size determines $h$.

\subsection{The first feasible index}
Put $j=\ceil{(t+1)/(k-1)}$. A candidate $B_h$ is nonempty precisely
when $t+h\le kh-1$, that is, $h\ge j$. Section~\ref{sec:pre} settles
both boundary cases for every $d\ge\max\{s,kr\}$.
\begin{itemize}
\item If $j=r$, then $R(d)=M(d)=\binom{kr-1}s$. All extremal
colours consist of every $s$-subset of the same $(kr-1)$-set.
\item If $j>r$, equivalently $s\ge kr$, then $R(d)=M(d)=0$.
Cross-dependence is equivalent to having an empty colour. The
remaining colours are unrestricted.
\end{itemize}

\subsection{A question from robust PCA}
Kong, Qiao and Sen~\cite[Lemmas~9 and~10, \S5.1]{KQS}
analyse basis pursuit for a vector in a known $p$-dimensional
subspace of $\mathbb R^d$. An adversary may change each entry on a
uniformly random $s$-set by at most one. For $0<u<2s$, an $\ell_1$
error of at least $u$ requires this set to belong to an exceptional
family. For $k=12p+1$ and $r=s-\floor{u/4}$, no $k$ members of
this family can be \emph{perfectly $r$-matched}, meaning that one
cannot select $r$ points from each with all $kr$ points distinct. Thus $r>s/2$ and $kr$ is
of order $ps$. The density of the family bounds the error probability.
Their aim was to obtain a near-optimal expected error bound under
$ps\le c_0d$ for a small absolute $c_0$, in place of $ps^2=O(d)$
(see \S6.1 and Appendix~B of the full version of~\cite{KQS}).

Their Conjecture~17 asks for the sharp bound $B_*$ for a family
containing no $k$ sets that can be perfectly $r$-matched.
When $s<2r$, equivalently $2t<s$, disjoint $r$-sets necessarily have
distinct witnesses. Thus for $k\ge3$, $s<2r$ and $d\ge\max\{s,Ckr\}$,
Theorem~\ref{main} gives the conjectured bound and all equality cases.
For $s\ge2r$ a single member of $\F$ may witness several disjoint
edges of $\partial_r\F$. We make no claim about distinct witnesses
in that range.

\subsection{Earlier bounds}
For $s=r$, Keevash, Lifshitz, Long and Minzer~\cite[Theorem~1.2]{KLLM}
proved the bound $|B_1|$ with the common $(k-1)$-set characterization
for $d\ge C_0kr$, where $C_0$ is absolute. Their theorem also allows
unequal uniformities. Ling~\cite[Theorem~1.2]{Ling} states the bound
$\max\{|B_1|,|B_r|\}$ for ordinary rainbow matching when $d\ge kr$,
$k,r\ge2$ and $k+r$ is sufficiently large.

To compare the clique bounds, write $x_+=\max\{x,0\}$. Since
\[
   \min_{E\in\binom Sr}|E\cap U|=(|S\cap U|-t)_+,
\]
the $s$-cliques in the $r$-graph of all $r$-sets meeting $[kh-1]$
in at least $h$ points are exactly $B_h$. For $r=2$ the single-family
equality $M(d)=\max\{|B_1|,|B_2|\}$ therefore follows from
Wang~\cite[Theorem~1.2 of the preprint]{Wang} with matching number
at most $k-1$.

In the single-family theorem of Liu and Wang~\cite[Theorem~4]{LW},
the matching number is at most $k-1$ in our notation. Their index
is then $1+\floor{t/(k-1)}=j$. They obtain $M(d)=|B_j|$ under
any of the following conditions.
\[
\begin{array}{ll}
 0\le t\le k-2,
    &d\ge4(k-1)(er)^{t+2},\\[2pt]
 k-1\le t<(r-1)(k-1),
    &d\ge4r^2(k-1)\big(er/(j-1)\big)^{t+j},\\[2pt]
 (r-1)(k-1)\le t\le r(k-1)-1,
    &d\ge kr-1.
\end{array}
\]
The endpoint $kr-1$ in the last row is theirs. Our standing
assumption is $d\ge\max\{s,kr\}$. For $r=1$ the bound follows
directly, since all members together use at most $k-1$ points.

In their rainbow theorem~\cite[Theorem~6]{LW}, $k$ counts colours.
Write $T$ for their common upper bound on the clique sizes.
Suppose $r\le s_i\le T\le r+k-2$ for all $i$ and
$d\ge4k(T-r+2)(er)^{T-r+2}$. If the $r$-shadows of
$\F_i\subseteq\binom{[d]}{s_i}$ are cross-dependent, then for some $i$
\[
         |\F_i|\le\sum_{\ell=0}^{r-1}
                   \binom{k-1}{s_i-\ell}\binom{d-k+1}{\ell}.
\]
Indeed, if every inequality failed, the $s_i$-cliques in each
$\partial_r\F_i$ would outnumber those in the graph of all $r$-sets
meeting $[k-1]$, giving a rainbow matching. With $s_i=T=s$ this yields
\[
   R(d)=M(d)=|B_1|\quad\text{for}\quad
      0\le t\le k-2,\qquad d\ge4k(t+2)(er)^{t+2}.
\]
Theorems 4 and 6 of the published paper are Theorems 1.4 and 1.6,
respectively, in version 2 of the preprint of~\cite{LW}.

For a common clique size, Theorem~\ref{main} allows arbitrary $t=s-r$
and gives the uniform condition $d\ge\max\{s,Ckr\}$. For $t=1$
and fixed $k$ this reduces the order of the sufficient bound from
cubic to linear in $r$. The absolute constant $C$ is large.
Liu and Wang also allow unequal clique sizes.

\subsection{Why the maximizing index matters}
For fixed $k,r,t$ with $j\le r$, the first feasible candidate $B_j$
is the largest for all sufficiently large $d$. Indeed, for $h\ge j$ the sum
in Theorem~\ref{main} is a polynomial in $d$ of degree $r-h$ with
positive leading coefficient, from the term $\ell=r-h$.
Can we still use $B_j$ whenever $d\ge Ckr$ for an absolute $C$?

Take $k=3$, $t=2j-1$, $r=2j+1$ and $d=j^2$, and let $j$ tend
to infinity. Then $s=4j$ and $2t<s$. Each member of $B_j$ contains
the first $3j-1$ points, leaving $j+1$ points to choose from the
other $n=d-3j+1$. Counting only the members of $B_{j+1}$ omitting
exactly two of the first $3j+2$ points gives
\[
 \frac{|B_{j+1}|}{|B_j|}\ge
       \binom{3j+2}{2}\frac{\binom{n-3}{j}}{\binom{n}{j+1}}
       \sim \frac92 j .
\]
Thus even as $d/(kr)\to\infty$, the next candidate can be larger
by an unbounded factor. We must therefore keep the competing
candidates in view. The proof finds a common index for the colours
without assuming which candidate is largest.

\subsection{Proof outline}
Suppose $j<r$ and the shadows are cross-dependent, with
$|\F_a|\ge B_*$ for all $a$. Shifting preserves these assumptions.
Among the $r$-subsets of $S$, the last $r$ points minimize the number
of positions used in every initial segment $[v]$ at once. This minimum is
$n_S(v)=(|S\cap[v]|-t)_+$. By Lemma~\ref{schedule}, cross-dependence after shifting means
\[
 \forall (S_1,\ldots,S_k)\in\F_1\times\cdots\times\F_k
 \quad\exists\,v\in[kr]\quad
 \sum_{a=1}^k n_{S_a}(v)>v .
\]
The overloaded segment may depend on the entire choice. We seek one
segment in which every set of every colour exceeds its share, namely
\[
 \exists\,c\in[r]\quad \forall\,a\in[k]\quad\forall\, S\in\F_a
 \qquad n_S(kc-1)\ge c .
\]
This is exactly $\F_a\subseteq B_c$ for all $a$. The size assumption
then forces equality throughout, including $|B_c|=B_*$. Lemma~\ref{undo}
recovers a common core on reversing the shifts.

\smallskip
\noindent\emph{Large $k$.}
If $i=n_S(v)>v/k$, then $v\le ki-1$, so $S$ \emph{hits} $i$, meaning $S\in B_i$.
Summing over all hits could cost a factor of $r$. Section~\ref{sec:many}
compares the $t+i$ points needed for a hit with the contribution $i$,
calling $i$ \emph{dense} if $(t+i)/i\ge A$ for a large constant $A$ with $k\ge10A$.
For $j\ge2$, $t\ge(k-1)(j-1)$ gives $(t+j)/j\ge(k+1)/2$.
If $j$ is not dense, then $j=1$ and the later candidates have negligible
total size by a ratio estimate. We go straight to Section~\ref{sec:outside} with $c=1$.

In the dense case, $(t+j)/j\ge A$, we try to pair the colours.
A pair is \emph{compatible} if we can choose two sets whose combined
contribution is at most $2v/k$ for every $v$. For an incompatible
pair, every set in at least one colour hits an index. For such a set $S$ with last hit $i$, take the
least $w$ such that $x=n_S(v)>0$ implies $x+|x-i|/2\le v/k+w$.
This width localizes the hits, since $x>v/k$ forces $|x-i|<2w$. Lemma~\ref{width} bounds the number
of wide sets with last hits near a given index by a small multiple
of $B_*$ independent of $r$.

After discarding a small exceptional class, both contributions
$x,y$ to an overload are positive. If $S$ is narrow ($w\le1/32$), then $2w<1$,
so $x+y>2v/k$ gives $y\ge x+|x-i|\ge i$ by integrality.
If $y=i$, then $x\le i$ and $v<ki$, so the partner hits $i$.
Otherwise $y>i$ and $v/k<(x+y)/2\le y-(y-i)/4$.
Too few partners can reach $y$ this early, so almost all hit $i$.
We can then reverse the roles.

If no narrow set
remains, we find two sets in the first colour whose last hits
are far apart compared with both widths. The \emph{same} partner
in the other colour must overload a segment with each of them.
This forces two intersection bounds on that partner. Given the count
in the longer segment, the shorter segment forces unusually few
points in the difference. The resulting joint bound decays exponentially
with the separation and leaves too few partners.

Thus both colours of an incompatible pair \emph{concentrate} at the
same index $i$, with very few sets outside $B_i$. This index is unique.
Group colours by index, leaving each unclassified colour alone.
Pairs across groups are compatible. For even $k$, unless one group
has a majority, we can pair across groups and add the bounds to get a
matching. For odd $k$ we first set aside a compatible singleton or
triple if possible, then pair as before. If neither exists, a three-colour
argument forces all colours to concentrate together. In every case
at least $(k-1)/2$ colours concentrate at a common index $c$.

Section~\ref{sec:outside} rules out even one set outside $B_c$.
Such a set saves a position at $kc-1$, just where $k$ members of
$B_c$ would overload the segment. It may, however, use several
positions immediately afterwards. We choose how many colours to
use outside $B_c$ and, if necessary, delay the later entries of
the other colours so that all initial segments fit at once.

\smallskip
\noindent\emph{A fixed number of colours.}
At $v=ki-1$, two contributions of $i$ sum to more than $2v/k$,
yet a third colour contributing $i-1$ brings the total within $3v/k$.
A single position can thus spoil a pairing. Section~\ref{sec:all} treats all
colours at once. Shifting lets us move points to the left, so the last
$r$ points of each set serve as deadlines. Split $[kr]$ into blocks of $k$.
If all $k$ deadlines for block $i$ reach $ki-1$, we only need one to
reach $ki$. The colour taking the last position may vary by block.

For small $j$ the counts decay fast enough to locate the obstruction
at $j$. For large $j$ we seek one set per colour whose deadlines
all reach the next-to-last position of their blocks, with equality
in just one block. These blocks must coincide, or every block could be filled.
To find such sets, we first allow deadlines to fall short. We fix
sets in $k-1$ colours that together overload no segment and make
the shortfalls as small as possible. The remaining colour must
contribute to the overload. This limits the possible locations of
an early deadline in that colour. Counts at one or two such locations
rule out any unavoidable shortfall and then give a unique block of
equality. With this block fixed, we test arbitrary sets in each colour
and exclude the last exceptions by assigning positions directly.

\newpage
\section{Shifting and initial segments}\label{sec:pre}

For $x<y$, the shift $S_{xy}$ replaces $y$ by $x$ in a member
containing $y$ but not $x$ if the new set is absent.
On $r$-graphs simultaneous shifting preserves cross-dependence
by Huang, Loh and Sudakov~\cite[Lemma~2.1(iii)]{HLS}.
Here we shift the $s$-sets. This preserves their numbers and also
preserves cross-dependence of the shadows because
\[
                 \partial_r(S_{xy}\F)\subseteq S_{xy}(\partial_r\F).
\]

To recall the argument for $r$-graphs, a rainbow matching after the
shift contains at most one new edge $E$, since each new edge contains
$x$. If there is one, replace $x$ by $y$ in $E$.
The only possible conflict is with a second edge $F$ containing $y$.
It survived the shift and avoids $x$, so in that case both sets
\[
 (E\setminus\{x\})\cup\{y\},\qquad (F\setminus\{y\})\cup\{x\}
\]
belong to their original colours. They are disjoint and have union $E\cup F$.

To verify the inclusion, consider an edge on the left. If it contains
$y$ but not $x$, its witness either contains both or has both versions
in $\F$. Hence both versions of the edge were present before the shift.
If the edge is new, it comes from a new witness and must contain $x$.
Replacing $x$ by $y$ gives an old edge. All other edges survive unchanged.

Every nontrivial shift decreases the sum of all entries. We may thus
assume the families, and hence their shadows, are \emph{shifted},
that is, closed under decreasing entries coordinatewise.

For $S=\{s_1<\cdots<s_s\}$ and
$1\le i\le r$ put
\[
 D_i=ki-1,\qquad Q_i=t+i,\qquad X_i(S)=s_{Q_i}.
\]
Thus $X_1(S),\ldots,X_r(S)$ are the last $r$ points of $S$. We
say that $S$ \emph{hits} $i$ if $X_i(S)\le D_i$, or equivalently
$S\in B_i$. Write
\[
 n_S(v)=|\{i:X_i(S)\le v\}|=(|S\cap[v]|-t)_+ .
\]
Every $r$-subset of $S$ uses at least $n_S(v)$ positions in $[v]$.
For shifted families it suffices that these lower bounds, summed
over one choice per colour, fit in every initial segment
(see also~\cite[Lemma~2.1]{Ling}).
\begin{lemma}\label{schedule}
For shifted families, the $r$-shadows admit a rainbow matching if and
only if one can choose $S_a\in\F_a$ for $a\in[k]$ so that
\begin{equation}\label{prefix}
                  \sum_{a=1}^k n_{S_a}(v)\le v
                  \qquad(0\le v\le kr,\ v\in\mathbb Z).
\end{equation}
\end{lemma}
\begin{proof}
Given disjoint edges $E_a\subseteq S_a\in\F_a$, we have
\[
 \sum_{a=1}^k n_{S_a}(v)\le\sum_{a=1}^k|E_a\cap[v]|\le v .
\]
Conversely, assume~\eqref{prefix}. Sort the $kr$ entries $X_i(S_a)$
with multiplicity, retaining their colours and breaking ties arbitrarily.
The $b$th entry is at least $b$, since otherwise
$\sum_a n_{S_a}(b-1)\ge b$. Give position $b$ to its colour.
In each colour the assigned $r$-set is dominated coordinatewise by
the last $r$ points of $S_a$, so it lies in the shifted shadow.
Its witness may differ from $S_a$.
\end{proof}

We can also assign positions directly. It suffices to assign all
entries distinct positions, in increasing order within each colour,
with each position at most the corresponding $X_i(S_a)$.

\subsection{Boundary cases}
\emph{If $j>r$,} then $s\ge kr$. Given a member of each colour,
choose $r$ unused points from each in turn. Even the last has at
least $s-(k-1)r\ge r$ points left. Thus cross-dependence is equivalent
to an empty colour, and $R(d)=M(d)=B_*=0$.

\newpage
\emph{If $j=r$,} the only nonempty candidate is $B_r=\binom{[kr-1]}s$.
Suppose all sizes are at least $|B_r|$. Before the last block we have
\[
 X_i(S)\ge t+i\ge(k-1)(r-1)+i\ge ki\qquad(1\le i<r).
\]
Thus the $k$ positions ending at $ki$ can be assigned in any order.
If some shifted family has a member with $X_r\ge kr$, give it position
$kr$. Each other family can supply a member with $X_r\ge kr-1$,
since $\binom{kr-2}s<|B_r|$. This fills the last block and gives
a matching. In its absence all shifted families equal $B_r$.

\subsection{Reversing a shift}
The following argument applies to every nonempty candidate.
\begin{lemma}\label{undo}
Suppose $j\le h\le r$ and one simultaneous shift turns a system with
cross-dependent shadows into $k$ copies of $\B_h(U)$. The original
families were all copies of $\B_h(U')$ for a common $(kh-1)$-set $U'$.
\end{lemma}
\begin{proof}
Write $y\to x$ for the shift. If $x,y$ are on the same side of $U$,
each pair interchanged by the transposition is wholly present or
wholly absent. The case $y\in U$, $x\notin U$ is impossible, since
some pair would contain only the version using $y$. Such pairs
exist since $t+h-1\le kh-2$ and $d-kh\ge k(r-h)$.

Suppose $x\in U$ and $y\notin U$. Put
\[
 D=U\setminus\{x\},\qquad V=[d]\setminus(U\cup\{y\}),\qquad \ell=r-h .
\]
The shift loses information only on pairs with exactly one version
in $\B_h(U)$. For each colour and each
$W\in\binom D{t+h-1}$, $Z\in\binom V\ell$, exactly one of
\[
                W\cup Z\cup\{x\},\qquad W\cup Z\cup\{y\}
\]
was present. We show that all these choices agree.

\emph{Comparing two colours.}
Take choices in distinct colours with $Z_1\cap Z_2=\varnothing$.
Suppose we can choose disjoint
$A_i\in\binom{W_i}{h-1}$ for $i=1,2$. Opposite choices would give
two disjoint shadow edges
\[
             A_1\cup Z_1\cup\{x\},\qquad A_2\cup Z_2\cup\{y\}.
\]
There is room to complete the matching, since
\[
 |D\setminus(A_1\cup A_2)|=(k-2)h,\qquad
 |V\setminus(Z_1\cup Z_2)|\ge(k-2)\ell .
\]
Give each remaining colour $h$ unused points of $D$ and $\ell$ of $V$,
all distinct. If $t+h\le |D|$, extend its $h$ points to $t+h$ in $D$.
Together with its tail this gives a witness unchanged by the shift.
If $t+h=|D|+1$, either version with $W=D$ gives a witness.
This contradiction proves agreement.

\emph{Comparing arbitrary choices.}
The two choices may now be in the same colour and may overlap.
Take any $A_i\in\binom{W_i}{h-1}$. The bounds $|D\setminus(A_1\cup A_2)|\ge(k-2)h$
and $|V\setminus(Z_1\cup Z_2)|\ge(k-2)\ell$ still hold. Since $k\ge3$, in a colour different from
both we can choose
\[
 A_3\in\binom{D\setminus(A_1\cup A_2)}{h-1},\qquad
 Z_3\in\binom{V\setminus(Z_1\cup Z_2)}\ell .
\]
Extend $A_3$ to any $W_3\in\binom D{t+h-1}$. Only $A_3$ has to avoid
$A_1\cup A_2$. Comparing each choice with this third one proves
agreement throughout. Hence $U'=U$ or $U'=(U\setminus\{x\})\cup\{y\}$.
\end{proof}
Applying Lemma~\ref{undo} in reverse order proves the equality
statement for $j=r$. If $s\le d<kr$, outside our standing assumptions,
the whole level is admissible by cardinality alone. If $s>d$, all
families are empty.

\newpage
\section{Counting sets in initial segments}\label{sec:counts}

Assume henceforth $j<r$. Put $L=D_j=kj-1$ and $m=r-j$.
The families are shifted, their shadows are cross-dependent and
$|\F_a|\ge B_*$ for all $a\in[k]$. By Lemma~\ref{undo} it suffices
to show that all families equal the same $B_c$.

We give two sufficient bounds of the form $d\ge L+\Lambda m$.
Sections~\ref{sec:many} and~\ref{sec:outside} use
\begin{equation}\label{big}
         k\ge10^6,\qquad A=10^5,\qquad C_1=e^{8A},
                       \qquad \Lambda=C_1 k .
\end{equation}
Section~\ref{sec:all} uses only Sections~\ref{sec:pre} and~\ref{sec:counts}
and gives a bound for each fixed $k$ with
\begin{equation}\label{small}
                       k\ge3,\qquad \Lambda=2^{200k}.
\end{equation}
Since $L+km=kr-1$, an absolute $C$ exceeding $C_1$ and the
finitely many values $2^{200k}/k$ for $3\le k<10^6$ suffices.
The estimates below are chosen for convenience.

\smallskip
\noindent\textbf{Normalized counts.}
Write $\mu(\mathcal A)=|\mathcal A|/B_*$ for any collection of
$s$-sets, including one given by a condition on $S$. This quantity
may exceed one. The size hypothesis gives, for any colour and candidate,
\[
 \mu(B_i\setminus\F_a)-\mu(\F_a\setminus B_i)
       =\mu(B_i)-\mu(\F_a)\le0 .
\]
We shall count first the sets attaining the threshold exactly. Put
\[
 H_i=\frac{\binom{D_i}{Q_i}\binom{d-D_i}{r-i}}{B_*}
 \qquad (j\le i\le r).
\]
Thus $H_i\le1$ is the normalized count for \emph{exactly} $Q_i$ points
in $[D_i]$. Within this class the choices on the two sides of
$D_i$ are independent uniform subsets of the prescribed sizes.
To convert a probability in this experiment to a normalized count,
multiply by $H_i$.
Under either~\eqref{big} or~\eqref{small} we have
\begin{equation}\label{basic}
 \frac{r-i}{d-D_i}\le\frac1\Lambda,\qquad
 H_i\le\mu(B_i)\le(1+10k/\Lambda)H_i .
\end{equation}
Indeed, $d-D_i\ge\Lambda(r-i)$. Starting at $q=Q_i$, increase
$q=|S\cap[D_i]|$ one point at a time. The ratio of the term at $q+1$
to the nonzero term at $q$ is
\[
 \frac{D_i-q}{q+1}\,\frac{s-q}{d-D_i-s+q+1}
 \le k\,\frac{r-i}{d-D_i-(r-i)+1}\le\frac{2k}{\Lambda}.
\]
Summing proves~\eqref{basic}. The same ratio bound holds on shortening
the initial segment. The extra $b$ positions then available in the
tail cost at most
\begin{equation}\label{restore}
 \frac{\binom{d-D_i+b}{r-i}}{\binom{d-D_i}{r-i}}
 \le (1-1/\Lambda)^{-b}\le e^{2b/\Lambda}\qquad(b\ge0).
\end{equation}
All segment lengths in counting formulas are integers. In particular
$X_i<ki-kz$ means $X_i\le D_i-\floor{kz}$.

For $j\le i\le r$, shortening $[D_i]$ by $b$ positions while
still requiring $Q_i$ points gives
\[
 \frac{\binom{D_i-b}{Q_i}}{\binom{D_i}{Q_i}}
 \le\min\left\{\left(1-\frac{Q_i}{D_i}\right)^b,
                   \left(1-\frac b{D_i}\right)^{Q_i}\right\}
 \qquad(0\le b\le D_i).
\]
The first bound exposes the $b$ positions to be missed and the second
the $Q_i$ points to be chosen. At $b=0$ both bounds equal one.

If $Y$ counts the points in $b$ prescribed positions of a uniform
sample of proportion $p$ without replacement, then for $0\le z\le1$
\begin{equation}\label{moment}
                    \E z^Y\le (1-p+pz)^b .
\end{equation}
Expand the product of $z+(1-z)\ind_{\{\text{position missed}\}}$.
The probability of missing $u$ specified positions is at most
$(1-p)^u$. Likewise, the chance of taking them all is at most $p^u$.

\section{Finding a common index for many colours}\label{sec:many}
Here and in Section~\ref{sec:outside} assume $d\ge L+\Lambda m$
with~\eqref{big}. For $j\le i\le r$ the ratios
$\alpha_i=Q_i/i=1+t/i$ are nonincreasing. When $\alpha_i$ is large, a hit at $i$
requires many points near the beginning of $[d]$. When $\alpha_i$
is small, we can compare successive terms $H_i$ directly. Call $i$
\emph{dense} if $\alpha_i\ge A$, and put
\[
           g=\max\big(\{j\}\cup\{i:j\le i\le r,\ \alpha_i\ge A\}\big).
\]
For $g\le i<r$ we have $\alpha_i\le2\alpha_{i+1}<2A$.
Using $Q_i/(D_i+1)=\alpha_i/k$, we get
\[
 \frac{\binom{D_i+k}{Q_i+1}}{\binom{D_i}{Q_i}}
 =\frac{D_i+k}{Q_i+1}\prod_{a=1}^{k-1}\frac{D_i+a}{D_i-Q_i+a}
 \le k(1-2A/k)^{-k}\le k e^{4A}.
\]
The last step uses $2A/k\le1/5$ and $-\log(1-x)\le 2x$ on $[0,1/2]$.
The ratio of the complementary binomial coefficients is at most
$(r-i)/(d-D_i)\le 1/\Lambda$. By~\eqref{big} this gives
$H_{i+1}\le e^{-4A}H_i$. Iterating from $H_g\le1$ and summing
by~\eqref{basic} gives
\begin{equation}\label{sparse}
 H_{g+h}\le e^{-4Ah}\quad(1\le h\le r-g),\qquad
 \sum_{i=g+1}^r\mu(B_i)<10^{-100}.
\end{equation}
Throughout this section and Section~\ref{sec:outside}, indices of
sets stop at $r$. Only sums of numerical bounds are extended to
infinity. If $\alpha_j<A$, then $j=1$, since $j\ge2$ implies
$\alpha_j\ge1+(k-1)(j-1)/j$. In this case $g=j=1$ and we go
directly to Section~\ref{sec:outside} with $c=1$, using~\eqref{sparse}
without any concentration assumption. For the rest of this section
the dense indices are exactly $j,\ldots,g$.

\subsection{The last index hit by a set}
For dense $i$ and $z\ge1/32$, put $b=\floor{kz}$. The event
$X_i<ki-kz$ is empty if $D_i-b<Q_i$. Otherwise shorten $[D_i]$
by $b$ positions. By~\eqref{basic} and~\eqref{restore} we obtain
\begin{equation}\label{early}
 \mu(X_i<ki-kz)\le
 (1+10/C_1)(1-Q_i/D_i)^b e^{2b/\Lambda}
 \le e^{-Az/2}.
\end{equation}
The last inequality uses $b\ge kz-1$, $A/k\le1/10$ and
$Q_i/D_i\ge A/k$.
Since indices below $j$ cannot be hit, \eqref{sparse} and
\eqref{early} with $z=i/2$ imply
\begin{equation}\label{half}
              \mu(\exists i,\ X_i<ki/2)<10^{-12}.
\end{equation}

If $S$ hits some index, let $c(S)$ be its last hit. To locate the
indices at which $S$ can exceed its share, define
\[
 w(S)=\max_{1\le i\le r}\left(i+\frac{|i-c(S)|}{2}
                                     -\frac{X_i(S)}k\right).
\]
We call $w(S)$ the width of $S$. Its term at $c(S)$ is positive.
Whenever $i=n_S(v)>0$, we have
\[
    i+\tfrac12|i-c(S)|\le X_i(S)/k+w(S)\le v/k+w(S).
\]
In particular,
\[
                 i=n_S(v)>v/k\quad\Longrightarrow\quad |i-c(S)|<2w(S).
\]
We can thus count possible last hits in an interval whose length
depends on the width, independently of $r$.

\begin{lemma}\label{width}
For a dense index $c$ and $u\ge1/32$,
\begin{equation}\label{local}
             \mu(c(S)=c,\ w(S)\ge u)\le 10e^{-Au/10}.
\end{equation}
For any real $a$, summing over all dense last indices $c=c(S)$,
the sets with $w(S)\ge1/32$ and $|c-a|\le100w(S)$ have total
normalized count less than $10^{-12}$.
In particular this bound applies to the sets with dense last index
and $w(S)\ge c/12$.
\end{lemma}
\begin{proof}
A last hit at $c$ forces $|S\cap[D_c]|=Q_c$. An extra point
would give a hit at $c+1$ if $c<r$, and $Q_r=s$. We retain this
equality but drop the restriction on later hits when sampling.
The two parts are then independent and the layer has weight $H_c\le1$.

\emph{Indices $c-h$, $0\le h<c$.} If the term in the maximum reaches
$u$, then
\[
 X_{c-h}\le kc-k(h/2+u),\qquad
 D_c-X_{c-h}\ge\ceil{k(h/2+u)}-1.
\]
Discard the event if the first upper bound is nonpositive.
Only $h$ of the $Q_c$ points follow $X_{c-h}$, so the last
$\ceil{k(h/2+u)}-2$ positions contain at most $h$ points.
By~\eqref{moment} with $z=e^{-1}$ the probability is at most
\[
 \exp\left(h-(1-e^{-1})\frac Ak\big(k(h/2+u)-2\big)\right)
 \le e^{-A(h+u)/5}.
\]
\emph{Indices $c+h$, $1\le h\le r-c$.} Now use the last hit before
passing to the full layer. We need
\[
 k(c+h)\le X_{c+h}\le k(c+3h/2-u)
 \quad\Longrightarrow\quad h\ge2u .
\]
Thus at least $h$ of the first $2kh$ positions after $D_c$ are
selected. On the full layer this has probability at most
$\binom{2kh}{h}\Lambda^{-h}\le(2e/C_1)^h$. Summing gives
\[
 \mu(c(S)=c,\ w(S)\ge u)
 \le \frac{e^{-Au/5}}{1-e^{-A/5}}+
      \sum_{h\ge\max\{1,\ceil{2u}\}}(2e/C_1)^h
 \le 10e^{-Au/10}.
\]
For $u=2^b/32$, $b\ge0$, the interval $u\le w<2u$ allows at most
$400u+2$ values of $c$ with $|c-a|\le100w$. The sum of
$10(400u+2)e^{-Au/10}$ over $b$ is less than $10^{-12}$, since
the first term is $145e^{-A/320}$ and the ratio is at most
$2e^{-A/320}$. Take $a=0$ for the last assertion.
\end{proof}

We shall also use the bound, for $j\le c\le r$,
\begin{equation}\label{later}
             \mu\left(B_c\cap\bigcup_{i>c} B_i\right)<20/C_1 .
\end{equation}
By~\eqref{basic} extra points in $[D_c]$ cost at most $10/C_1$.
Given exactly $Q_c$ there, a hit at $c+h$ with $1\le h\le r-c$
requires at least $h$ of the next $kh$ positions, with probability
at most $(e/C_1)^h$.

\subsection{Two colours}
A group $J\subseteq[k]$ is \emph{compatible} if there are sets
$S_a\in\F_a$ for $a\in J$ such that
\[
 \sum_{a\in J} n_{S_a}(v)\le\frac{|J|v}{k}
 \qquad(v\in\mathbb Z,\ v\ge0).
\]
A partition into compatible groups gives~\eqref{prefix} by addition.
A singleton is compatible exactly when it contains a set hitting no
index, since $n_S(v)>v/k$ precisely when some $X_i(S)\le v<ki$.

A colour $a$ is \emph{concentrated at $c$} if $c$ is dense and
$\mu(\F_a\setminus B_c)<10^{-6}$. Two such indices for the same
colour would give an intersection of normalized count at least
$1-2\cdot10^{-6}$, contrary to~\eqref{later}.

\begin{lemma}\label{pair}
Suppose $d\ge L+\Lambda m$ with~\eqref{big}, $\alpha_j\ge A$ and both colours have
size at least $B_*$. If they are incompatible, they are concentrated
at the same dense index.
\end{lemma}
\begin{proof}
Denote the two families by $\F$ and $\mathcal G$. If both families contained
a set hitting no index, the pair would be compatible. Interchanging
them if necessary, we may assume that every member of $\F$ hits an
index. Discard temporarily from both families the exceptions
in~\eqref{half}, and from $\F$ also sets whose last hit exceeds $g$.
Both remaining normalized counts exceed $0.99$.

For each remaining pair $S\in\F$, $T\in\mathcal G$ there is a
prefix $[v]$ with $i+b>2v/k$, where $i=n_S(v)$ and $b=n_T(v)$.
Both counts are positive. For instance, $b=0$ would give
$X_i(S)\le v<ki/2$, excluded by~\eqref{half}.

The width of $S$ restricts the possible contributions of $T$. Put
$c=c(S)$ and $w=w(S)$. Then
\[
 i+\tfrac12|i-c|-w\le X_i(S)/k\le v/k<(i+b)/2,
 \qquad X_b(T)\le v .
\]
It follows that
\begin{equation}\label{incomp}
 b>c-2w,\qquad 2i<b+c+2w,\qquad
 \frac{X_b(T)}{k}-b<\frac{c+2w-b}{4}.
\end{equation}
Indeed, $b>i+|i-c|-2w\ge\max\{c,2i-c\}-2w$ and
$X_b(T)/k-b<(i-b)/2$. We have not assumed that $T$ hits any index.

\smallskip
\noindent\emph{A narrow set.}
Suppose some remaining $S$ has $w\le1/32$. By~\eqref{incomp},
$b\ge c$ and
\[
 \begin{aligned}
 b=c&\ \Longrightarrow\ i\le c\ \Longrightarrow\ X_c(T)<kc,\\
 b>c&\ \Longrightarrow\ X_b(T)<kb-k(b-c)/8 .
 \end{aligned}
\]
The latter events cost at most $\sum_{h\ge1}e^{-Ah/16}+10^{-100}$
by~\eqref{early} and~\eqref{sparse}. Adding back the exceptions
in~\eqref{half} gives $\mu(\mathcal G\setminus B_c)<10^{-6}$.

To reverse the roles we need just one narrow set in $\mathcal G$.
By~\eqref{local} and~\eqref{later}, some $T\in\mathcal G$ has
$c(T)=c$ and $w(T)\le1/32$. It satisfies the restriction
in~\eqref{half}, since a violation would give $w(T)>c/2$.
Now use $T$ as the first set in~\eqref{incomp}. Its partner need
not hit an index, so we can test every member of $\F$ except those
in~\eqref{half}. This gives $\mu(\F\setminus B_c)<10^{-6}$.

\smallskip
\noindent\emph{Two separated last hits.}
Suppose every remaining $S\in\F$ has $w>1/32$. We seek two sets
with too few partners in common. Choose one of minimum width and
apply Lemma~\ref{width} with its last index as centre. For a second
set outside the exceptional collection the two last indices differ
by more than $100$ times the width of the second, which is at least
that of the first. Write $(c,w),(c',w')$ in order of increasing
last index. Then $c'-c>100W$ for $W=\max\{w,w'\}$.

Each remaining $T\in\mathcal G$ must satisfy~\eqref{incomp} with both
of these sets, possibly at two different initial segments. If
$b>c+8w$, then $X_b(T)<kb-k(b-c)/8$, with the same exceptional
bound as before. Excluding this possibility for either set leaves
a normalized count greater than $0.98$ in $\mathcal G$. Put
$v_0=\ceil{kW}$. For each remaining $T$ there are counts
$1\le b<b'\le r$ satisfying
\begin{equation}\label{both}
 \begin{gathered}
 c-2w<b\le c+8w,\qquad c'-2w'<b'\le c'+8w',\\
 X_b(T)\le D_b+v_0,\qquad X_{b'}(T)\le D_{b'}+v_0 .
 \end{gathered}
\end{equation}
For the second line, round $X_b(T)/k-b<w$ and the corresponding
inequality at $b'$.

\smallskip
\noindent\emph{Two initial segments of the same set.}
Fix $b,b'$ in~\eqref{both} and put $\Delta=b'-b$. We will bound
the normalized count of sets $T$ meeting both requirements by $2e^{-A\Delta/5}$.
The two segment lengths differ by $k\Delta$, but their required
counts differ by only $\Delta$. Write
\[
 P=D_{b'}+v_0,\quad P-k\Delta=D_b+v_0,\qquad
 Q=Q_{b'},\quad Q-\Delta=Q_b .
\]
On the layer $|T\cap[P]|=Q+\ell$, the shorter segment must contain
at least $Q-\Delta$ points. Thus the difference of the two segments
must be sparse, as in Figure~\ref{fig:prefixes}.
\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,thick]
 \fill[paleblue] (0,0) rectangle (7,.70);
 \fill[palerust] (7,0) rectangle (11.8,.70);
 \draw[inkblue] (0,0) rectangle (11.8,.70);
 \draw[inkblue] (7,0)--(7,.70);
 \draw[inkblue,decorate,decoration={brace,amplitude=4pt}]
       (0,.83)--(11.8,.83) node[midway,above=4pt] {$Q+\ell$ points of $T$};
 \node[inkblue] at (3.5,.35) {at least $Q-\Delta$ points};
 \node[inkrust] at (9.4,.35) {at most $\Delta+\ell$ points};
 \node[below=2pt] at (0,0) {$0$};
 \node[below=2pt] at (7,0) {$P-k\Delta$};
 \node[below=2pt] at (11.8,0) {$P$};
\end{tikzpicture}
\captionof{figure}{The short prefix forces an upper bound on the
number of points in the last $k\Delta$ positions.}\label{fig:prefixes}
\end{minipage}
\par\medskip

We need $b'\ge j$, but we impose no such restriction on $b$.
By~\eqref{both},
$\Delta\ge90W$ and $r\ge b'\ge j+98W$. In particular
\[
 \begin{aligned}
 v_0&\le 2kW\le km, & P&\le L+2km,\\
 D_{b'}-Q&\ge(k-1)(b'-j)\ge v_0, &
 \frac QP&\ge\frac{Ac'-2W}{k(c'+10W)}\ge\frac A{2k}.
 \end{aligned}
\]
The last estimate uses $Q\ge Q_{c'}-2W$, the density of $c'$ and
$c'>100W$.

\smallskip
\noindent\emph{Counting the possible partners.}
Write $\tau=(P-Q)/P$ for the vacant fraction at the threshold $Q$.
A small $\tau$ makes it expensive to extend $[D_{b'}]$ to $[P]$,
but also makes a sparse final segment unlikely. Each extra point
allowed there will cost $e/\tau$ in the lower tail estimate.
We keep a factor $\tau$ per extra point when counting the layer.

We claim that
\begin{equation}\label{tau}
 \mu\bigl(|T\cap[P]|=Q+\ell\bigr)
       \le \tau^{-2v_0}(4\tau/C_1)^\ell\qquad(\ell\ge0).
\end{equation}
For $\ell=0$ compare with $H_{b'}$. The tail factor decreases, and
each additional initial position costs at most $D_{b'}/(D_{b'}-Q)$.
The logarithm of this factor exceeds $-\log\tau$ by
\[
 \log\left(1+\frac{v_0 Q}{P(D_{b'}-Q)}\right)
 \le Q/P\le-\log\tau .
\]
Since $P\le L+2km$ and $r-b'\le m$,
\[
 d-P-(r-b')+1\ge(\Lambda-2k-1)m\ge \Lambda m/2.
\]
Thus each additional point costs a factor at most
$\frac{P-Q}{Q+1}\frac2\Lambda\le 4\tau/C_1$, by $Q/P\ge A/(2k)$.
This proves~\eqref{tau}.

Now sample uniformly from the whole layer with $Q+\ell$ points
in $[P]$, whenever it is nonempty. Each choice has equally many
completions. For $Y=|T\cap(P-k\Delta,P]|$ we need
\[
 Y\le\Delta+\ell,\qquad
 \text{whereas}\qquad \E Y=k\Delta\,\frac{Q+\ell}{P}\ge A\Delta/2 .
\]
Since $(Q+\ell)/P\ge1-\tau$, \eqref{moment} and Markov's inequality give
\[
 \begin{aligned}
 \Pr(Y\le\Delta+\ell)
 &\le(e/\tau)^{\Delta+\ell}\E(\tau/e)^Y\\
 &\le(e/\tau)^{\Delta+\ell}\bigl(\tau+(1-\tau)\tau/e\bigr)^{k\Delta}\\
 &\le(e/\tau)^{\Delta+\ell}\tau^{(1-1/e)k\Delta},
 \end{aligned}
\]
using $1+(1-\tau)/e\le\tau^{-1/e}$. Multiplying by~\eqref{tau}
cancels $\tau^\ell$ against $\tau^{-\ell}$. Summing over the layers,
we obtain the bound
\[
 e^\Delta\tau^{(1-1/e)k\Delta-\Delta-2v_0}
       \sum_{\ell\ge0}(4e/C_1)^\ell
 \le 2e^\Delta\tau^{k\Delta/2}\le 2e^{-A\Delta/5},
\]
since $2v_0\le4kW\le4k\Delta/90$ and $-\log\tau\ge A/(2k)$.
Finally, there are at most $(10W+2)^2$ pairs in~\eqref{both}.
As $\Delta\ge90W$, their combined contribution is at most
\[
              2(10W+2)^2e^{-18AW}<0.01
\]
(the bound decreases for $W\ge1/32$), whereas the remaining
members of $\mathcal G$ have normalized count greater than $0.98$.
\end{proof}

\newpage
\subsection{Pairing the colours}
\begin{lemma}\label{majority}
Suppose $d\ge L+\Lambda m$ with~\eqref{big} and $\alpha_j\ge A$. If the shifted
families have cross-dependent shadows and each has size at least
$B_*$, then at least $(k-1)/2$ colours are concentrated at a common
dense index.
\end{lemma}
\begin{proof}
Group concentrated colours by their common index, giving each
other colour a group of its own. By Lemma~\ref{pair}, colours from
different groups are compatible in pairs.

For even $k$ take all $N=k$ colours. For odd $k$, if possible, set
aside a compatible singleton or triple, leaving $N=k-1$ or $N=k-3$.
If each remaining group has size at most $N/2$, list the colours
group by group and pair positions $i$ and $i+N/2$ for $1\le i\le N/2$.
Each pair meets two groups. Together with any colours set aside,
this gives a partition into compatible parts, a contradiction.
Thus some group has size greater than $N/2\ge(k-3)/2$, as required.

It remains to consider odd $k$ when every set hits some index and
no triple is compatible. Fix three colours. In each discard sets whose
last index exceeds $g$ or whose width is at least $c(S)/12$.
The loss is less than $2\cdot10^{-12}$ by~\eqref{sparse} and
Lemma~\ref{width}. Choose one remaining set per colour in the triple,
with last hits $c_a$ and widths $w_a$. Some initial segment gives
counts $i_a$ with $\sum i_a>3v/k$, where $v$ is its length.
Let $I=\{a:i_a>0\}$ and $p=|I|$. Summing the
width inequality over $I$ gives
\[
    (1-p/3)\sum_{a\in I}i_a+\tfrac12\sum_{a\in I}|i_a-c_a|
    <\sum_{a\in I} w_a .
\]
For $p\le2$ the left side is at least $\sum_{a\in I} c_a/3$,
a contradiction.
Thus $p=3$. Write $W=\max_a w_a$. Each $i_a$ is less than the
mean of the three counts plus $W$. The smallest is therefore greater
than the mean minus $2W$. Hence
\[
 \max_a i_a-\min_a i_a<3W,\qquad \sum_a|i_a-c_a|<6W .
\]
By the triangle inequality the last hits satisfy
$\max_a c_a-\min_a c_a<9W$.

Take a minimum-width set in each of the three colours. If the largest
of the three widths is greater than $1/32$, vary the set in that
colour while fixing the other two. By minimality its width remains
the largest of the three, so its last index is within nine times its
own width of a fixed index, contradicting
Lemma~\ref{width}. Thus the three minimum-width sets have a common
last index $c$, since $9/32<1$. Fixing two of them, any remaining
set of the third colour with a different last index has width greater
than $1/32$ and again lies in the exceptional collection of
Lemma~\ref{width}. The total lost is less than $10^{-6}$.
This holds for every triple. Triples sharing a colour have the same
index by uniqueness, so all colours concentrate at the same index.
\end{proof}

\section{Eliminating sets outside the common family}\label{sec:outside}

Keep~\eqref{big}. If $\alpha_j\ge A$, take $c$ from
Lemma~\ref{majority}. Otherwise $c=g=1$ and only~\eqref{sparse}
is needed from Section~\ref{sec:many}. Order the colours by the
normalized counts of their sets outside $B_c$,
\[
 \delta_1\ge\cdots\ge\delta_k,\qquad
 \delta_\gamma=\mu(\F_\gamma\setminus B_c)\quad (\gamma\in[k]).
\]
Since $\mu(\F_\gamma)\ge1\ge\mu(B_c)$,
\begin{equation}\label{budget}
                 \mu(B_c\setminus\F_\gamma)\le\delta_\gamma .
\end{equation}
A set $S$ outside $B_c$ has $n_S(kc-1)\le c-1$, saving one
position at $kc-1$. Its next few points, however, may be close to
$kc$. We must also satisfy~\eqref{prefix} just beyond this segment.
Let $a$ count the outside choices and $u$ the delay for the others.
We first try to make these choices with $u=0$. If necessary,
we use just one outside set and allow a delay.

\subsection{Two counts}
\emph{Inside $B_c$.} Count $c$ positions per colour as a starting
point. At $v<kc$ the choices must save $kc-v$ positions in all.
The $a$ outside sets save at least $a$. An inside set with exactly
$Q_c$ points in $[D_c]$ uses at most $c$ positions, so we need
savings from inside sets only for $v<kc-a$. At $v=kc+q$ there are just $q$
extra positions for all $k$ colours. We reserve the first $u$ for
the outside sets.

\newpage
Suppose $H_c>0.97$. We check this when we need inside sets.
Let $1\le a\le k$ and $0\le u\le r-c$ be integers, with $a/k\le3/5$
or $c=1$. Among sets with exactly $Q_c$ points in $[D_c]$, consider
those satisfying
\begin{equation}\label{inner}
 \begin{aligned}
 X_c&\ge kc-a,\\
 X_{c-h}&\ge kc-kh/8 &&(1\le h<c),\\
 X_{c+h}&\ge kc+2kh+u &&(1\le h\le r-c).
 \end{aligned}
\end{equation}
For each integer $0\le v\le kr$, the corresponding bounds in~\eqref{prefix} are
\[
\begin{aligned}
 n_S(v)&\le c-1                 &&(v<kc-a),\\
 n_S(v)&\le (c-8z)_+           &&(v=kc-kz,\ z>1),\\
 n_S(v)&\le c+(q-u)_+/(2k)    &&(v=kc+q,\ q\ge0).
\end{aligned}
\]
Indeed, in the second bound, $i=n_S(kc-kz)<c$ by the first.
If $i>0$, use $h=c-i$ in~\eqref{inner} to get
$kc-k(c-i)/8\le X_i\le kc-kz$. For the third bound take
$h=n_S(kc+q)-c$ whenever this is positive.

The normalized count of these sets is at least
\begin{equation}\label{innercost}
                         0.9(a/k)(1-2/\Lambda)^u .
\end{equation}
The first line asks for a point in the last $\min\{a,D_c\}$ positions
of $[D_c]$. For $c=1$ its probability is at least
$\min\{a/(k-1),1\}\ge a/k$, including $a=k$.
Otherwise $c$ is dense and the probability is at least
$1-e^{-Aa/k}\ge a/k$ by concavity on $[0,3/5]$.

For each $1\le h<c$, the second line of~\eqref{inner} follows if
we take at least $h+1$ points in the last $\floor{kh/8}$ positions.
By~\eqref{moment}
the failure probability is at most
\[
 \exp\big(h-(1-e^{-1})A(h/8-1/k)\big)\le e^{-Ah/20}.
\]
Conditioning on the first line cannot increase this probability.
Indeed, given the number of points in the last $\floor{kh/8}$
positions, the chance of hitting the final $\min\{a,D_c\}$ positions is
nondecreasing in that number, since the two intervals are nested.
For the last line, leave the first $u$ positions after $D_c$ empty,
at cost a factor at least $(1-2/\Lambda)^u$ by successive exposure.
The remaining sampling proportion is at most $2/\Lambda$. The
chance of taking at least $h$ points in the next $2kh$ positions
for some $1\le h\le r-c$ is at most $\sum_{h\ge1}(4e/C_1)^h$.
Multiplying the resulting bounds by $H_c$ gives~\eqref{innercost}.

\emph{Outside $B_c$.} The following bound needs no lower bound on
$H_c$. For integers $1\le h\le r-c$ and $0\le Z\le kh$ we have
\begin{equation}\label{outsidecost}
 \mu(S\notin B_c,\ X_{c+h}\le D_c+Z)
 \le 2e^{2h/C_1}\left(\frac Z{kh}\right)^{h+1} H_{c+h}.
\end{equation}
Write $b=Q_c-|S\cap[D_c]|$. Then $b\ge1$, and
\[
 X_{c+h}\le D_c+Z
 \quad\Longleftrightarrow\quad
 |S\cap(D_c,D_c+Z]|\ge h+b .
\]
Thus $1\le b\le\min\{Q_c,Z-h\}$, with an empty sum giving zero.
For fixed $b$ the term for exactly $h+b$ points in this interval is
\[
 \binom{D_c}{Q_c-b}\binom Z{h+b}\binom{d-D_c-Z}{r-c-h}.
\]
Each additional point gives a ratio at most
$[Z/(h+b+1)](2/\Lambda)\le2/C_1$, so twice this term suffices.
For $Z=kh$ these terms, summed over $b$, count disjoint parts of
the layer of size $B_*H_{c+h}$. To shorten the interval use
\[
 \frac{\binom Z{h+b}}{\binom{kh}{h+b}}
 \le\left(\frac Z{kh}\right)^{h+1},\qquad
 \frac{\binom{d-D_c-Z}{r-c-h}}{\binom{d-D_{c+h}}{r-c-h}}
 \le e^{2(kh-Z)/\Lambda}\le e^{2h/C_1}
\]
by $b\ge1$ and~\eqref{restore}. This proves~\eqref{outsidecost}.

\subsection{Choosing how many colours to use outside}
\enlargethispage{1\baselineskip}
We need many outside sets before the cut and few missing inside
sets after it. Put
\[
 x=\max\big(\{0\}\cup\{i\in[k]:\delta_i\ge i/(100k)\}\big).
\]
Suppose first that $x\ge1$. Set $a=x$, $u=0$ and $y=x/k$.
At $kc+q$ the $k-x$ inside sets may use $q/(2k)$ extra positions
each. To divide the rest equally among the $x$ outside sets, choose
$\beta$ so that
\[
 \frac{k-x}{2k}+\frac{x}{\beta k}=1,
 \qquad\text{that is,}\qquad \beta=\frac{2y}{1+y}.
\]

In the dense case $y\le3/5$. Otherwise more than $(k+1)/2$ colours
would have outside count at least $y/100>10^{-6}$, contradicting
Lemma~\ref{majority}. In the other case $c=g=1$.
When $x=k$ no inside sets are needed. Otherwise,
\[
 \delta_{x+1}<\frac{x+1}{100k}\le\frac{y}{50},\qquad
 \mu(B_c)\ge1-\delta_{x+1}>1-y/50 .
\]
Hence $H_c>0.97$ by~\eqref{basic}. In each colour after the cut,
the supply in~\eqref{innercost} is at least $0.9y$, whereas
\eqref{budget} excludes at most $y/50$.

When the inside sets contribute nothing to $[v]$, the first $x$
colours have $v$ positions between them. To allow each at most $v/x$,
we require $X_i\ge xi$ for $i<c$, since entry $i$ first counts at
$v=X_i$. Thus in each of the first $x$ colours we seek an outside set with
\begin{equation}\label{outer}
 X_i\ge x i\quad (1\le i<c),\qquad
 X_{c+h}\ge kc+\beta kh\quad(1\le h\le r-c).
\end{equation}
Since $\delta_x\ge y/100$, it suffices to show that the normalized
count of exceptions outside $B_c$ is less than $y/100$.

A failure on the left requires a hit at $i<c$, so $j\le i<c$ and
$i$ is dense. For $y\ge1/10$, apply~\eqref{early} with $z=(1-y)i$
to get a bound $e^{-Ai/5}$. For $y<1/10$ count using the shorter
segment $[xi-1]$. By the second shortening bound in
Section~\ref{sec:counts}, the first binomial factor changes by at
most $((xi-1)/D_i)^{Q_i}\le y^{Q_i}$. Thus the normalized count is
at most $2y^{Q_i}e^{2i/C_1}\le2(3y)^{Ai}$. In either case summation
gives less than $y/1000$.

For $1\le h\le r-c$ take $Z=\ceil{\beta kh}\le kh$. Then
$Z/(kh)\le\beta+1/(kh)\le3y$ since $y\ge1/k$.
When $y\le10^{-5}$, summing~\eqref{outsidecost} over these $h$
bounds the normalized count of failures on the right by
$\sum_{h\ge1}2e^{2h/C_1}(3y)^{h+1}<20y^2<y/1000$.
Otherwise, if $c+h\le g$, we are in the dense case and
$1-\beta=(1-y)/(1+y)\ge1/4$.
A failure here gives $X_{c+h}<k(c+h)-k(1-\beta)h$, so
\eqref{early} bounds its normalized count by $e^{-Ah/8}$.
For $c+h>g$ a failure implies a hit and we use~\eqref{sparse}.
The sum is again less than $y/1000$. This proves the availability
of~\eqref{outer}, including the case $y=1$.

Write $S_\gamma$ for the choices just made. For $v<kc$ put
$z=(kc-v)/k$. The outside sets save at least one position each.
Once $z>y$, the inside sets save at least one as well. Thus
\[
 \sum_{\gamma=1}^k n_{S_\gamma}(v)\le
 \begin{cases}
 kc-x                  & 0<z\le y,\\
 k(c-1)                & y<z\le1,\\
 kc-8z(k-x)            & z>1,\ c\ge8z,\\
 x\cdot(v/x)           & z>1,\ c<8z .
 \end{cases}
\]
Each bound is at most $v=kc-kz$. Indeed, $z>1$ forces $c>1$ and
$k-x\ge2k/5$. In the third case use the saving $8z$ from each inside
set. In the last case only outside sets contribute, and any positive
$i=n_{S_\gamma}(v)$ satisfies $i<c$ and $xi\le X_i\le v$
by~\eqref{outer}.

For $v=kc+q$, $q\ge0$, the final bounds in~\eqref{inner}
and~\eqref{outer} give
\[
 \sum_{\gamma=1}^k n_{S_\gamma}(v)
 \le kc+(k-x)\frac{q}{2k}+x\frac{q}{\beta k}=v .
\]
Thus~\eqref{prefix} holds for every $v$. Lemma~\ref{schedule}
gives a rainbow matching, contradicting cross-dependence of the shadows.

\subsection{One outside set}
\enlargethispage{1\baselineskip}
We are left with $x=0$. Suppose $\delta_1>0$, so
$\delta_1<1/(100k)$. This may be too little to choose a set
by~\eqref{outer}. We take $a=1$ and delay the other colours.
As before, $H_c>0.97$. As the delay grows, the upper bound on outside losses
decreases faster than the lower bound on the inside supply.
Let $u$ be the least integer in $[0,r-c]$ for which
\[
                 T_u=\sum_{h=u+1}^{r-c}2e^{2h/C_1}(2/k)^{h+1}<\delta_1 .
\]
The sum is empty at $u=r-c$. Give the outside set the first $u$
positions after $kc$ and at most half the rest in each prefix.
Its $h$th extra entry needs offset at least $h$ for $h\le u$ and
$u+2(h-u)=2h-u$ for $h>u$. Thus we seek in colour 1 an outside set with
\begin{equation}\label{single}
                   X_{c+h}\ge kc+\max\{h,2h-u\}\qquad(1\le h\le r-c).
\end{equation}
Such a set exists. Strict increase from $X_c\ge kc$ gives the first bound. For
$h>u$ use~\eqref{outsidecost} with $Z=2h-u$ to bound the total
loss by $T_u$.

In every other colour take a set as in~\eqref{inner} with $a=1$
and this value of $u$. For $u=0$, \eqref{innercost} exceeds $\delta_1$.
For $u\ge1$, minimality gives
\[
 \delta_1\le T_{u-1}\le 4e^{2u/C_1}(2/k)^{u+1}
                        < (0.9/k)(1-2/\Lambda)^u .
\]
The last inequality holds at $u=1$ since $k\ge10^6$, and the ratios
on the two sides are respectively less than $3/k$ and greater than
$1/2$. Thus~\eqref{budget} permits all these choices.

Write $S_\gamma$ for these choices. For $v<kc$ repeat the preceding calculation with one outside
choice. It uses only~\eqref{inner} with $a=1$ and the outside
inequalities $X_c\ge kc$, $X_i\ge i$ for $i<c$, all satisfied here.
For $v=kc+q$, $q\ge0$, \eqref{single} allows the outside set at
most $\min\{q,(q+u)/2\}$ extra positions. No inside set uses any
until $q>u$. Hence
\[
 \sum_{\gamma=1}^k n_{S_\gamma}(kc+q)-kc
 \le\begin{cases}
 q & 0\le q\le u,\\[2pt]
 \dfrac{q+u}{2}+(k-1)\dfrac{q-u}{2k}
 = q-\dfrac{q-u}{2k} & q>u .
 \end{cases}
\]
Again Lemma~\ref{schedule} gives a rainbow matching, contradicting
cross-dependence of the shadows.
Hence $\delta_1=0$.
All shifted families are contained in $B_c$ and have size at least
$B_*$, so they equal $B_c$ and $|B_c|=B_*$. Lemma~\ref{undo} proves
Theorem~\ref{main} in the range~\eqref{big}.

\section{The argument for a fixed number of colours}\label{sec:all}

Assume $d\ge L+\Lambda m$ with~\eqref{small}. When $k$ is small,
the loss of a single position can prevent a pair of colours from
using only its share of every initial segment. We now consider all
$k$ colours together. We first find an index at which each colour
has few exceptions, by decay of successive counts for small $j$
and by locating an overloaded segment for large $j$.
Section~\ref{sec:last} then excludes every exception in either case.

\subsection{Numbering the initial segments}
Choose one set per colour. We try to assign the $k$ entries
$X_h(S)$, one per colour, to the block of $k$ positions ending
at $kh$. For $h<j$ we have $X_h(S)\ge kh$, so any order works.
If all entries reach $kh-1$, we need just one to reach $kh$.
Give its colour the last position and fill the rest in any order.
The colour taking the last position may vary from block to block.

For the remaining blocks write $h=j+i$. In this section the indices
of $B_i,H_i,D_i,Q_i$ run from $0$ to $m$ and refer to the original
index $j+i$. Thus $B_0$ is the first nonempty candidate.
Measure the offset of $X_{j+i}(S)$ from the penultimate position
$D_i$ by writing
\[
 D_i=L+ki,\quad Q_i=t+j+i,\quad e_i=D_i-Q_i,\qquad
 p_i(S)=s_{Q_i}-D_i\qquad(0\le i\le m).
\]
Here $s_{Q_i}=X_{j+i}(S)$ and a hit means $p_i\le0$.
We have $0\le e_0\le k-2$ and $e_i=e_0+(k-1)i$.
After the first $j-1$ blocks, subtracting $k(j-1)$ from each
remaining entry $s_{Q_i}$ gives
\begin{equation}\label{relative}
             k(i+1)-1+p_i(S)\ge i+1,\qquad 0\le i\le m ,
\end{equation}
since $t\ge(k-1)(j-1)$. Block $i$ now ends at $k(i+1)$.

\newpage
Suppose all offsets are nonnegative. A positive offset in each
column would let us fill the last position of every block and give
a matching. Hence some column $i$ consists of zeros. At this
\emph{common zero}, the first $i+1$ remaining entries in every colour
lie in the same prefix, forcing $k(i+1)$ entries into $k(i+1)-1$
positions (Figure~\ref{fig:blocks}).
\par\smallskip\noindent
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \start/\heading in {0/{All last positions filled},6.7/{A common zero}}{
 \begin{scope}[shift={(\start,0)}]
  \node[font=\small\bfseries] at (.45,1.4) {\heading};
  \node[anchor=east] at (-.72,.87) {Block $i$};
  \foreach \col in {0,1,2}{
    \node at (1.25*\col,.87) {$\col$};
  }
  \foreach \row in {1,2,3}{
   \node[anchor=east] at (-.72,.62-.62*\row) {Colour $\row$};
  }
  \draw[black!55] (-.56,.54)--(3.06,.54);
 \end{scope}}
 \foreach \col/\row in {0/1,1/0,2/0}{
   \draw[inkblue,fill=paleblue,rounded corners=2pt]
      (1.25*\col-.42,-.62*\row-.26) rectangle (1.25*\col+.42,-.62*\row+.26);
 }
 \draw[inkrust,fill=palerust,rounded corners=2pt]
      (7.53,-1.51) rectangle (8.37,.27);
 \foreach \row in {0,1,2}{
   \foreach \col in {0,1,2}{
    \ifnum\row=\col
      \node at (1.25*\col,-.62*\row) {$0$};
    \else
      \node at (1.25*\col,-.62*\row) {$+$};
    \fi
    \ifnum\col=1
      \node at (6.7+1.25*\col,-.62*\row) {$0$};
    \else
      \node at (6.7+1.25*\col,-.62*\row) {$+$};
    \fi
   }}
\end{tikzpicture}
\captionof{figure}{Offsets for $k=3$, $m=2$. On the left, the boxed $+$ signs
give colour $1$ the last position twice. On the right, block $1$
forces six entries into five positions.}
\label{fig:blocks}
\end{minipage}\par\medskip
With negative offsets we still have an overloaded prefix.
Otherwise sorting the remaining entries as in Lemma~\ref{schedule}
would complete the matching.

Write $(n)_u=n(n-1)\cdots(n-u+1)$. Comparing the two parts in $H_i$
gives, for $1\le i\le m$,
\begin{equation}\label{falling}
 \frac{H_i}{H_{i-1}}\le\frac1\Lambda\frac{(D_i)_k}{Q_i(e_i)_{k-1}}
                 \le\frac k\Lambda\left(\frac{eD_i}{e_i}\right)^{k-1}.
\end{equation}
Indeed, the ratio of the tail factors is at most
$(m-i+1)/(d-D_{i-1})$. For the other factor use
$(n)_u/n^u\ge u!/u^u\ge e^{-u}$ and $D_i/Q_i\le k$.
In particular,
\begin{equation}\label{decay}
          D_i/e_i\le2^{32}\quad\Longrightarrow\quad
          H_i/H_{i-1}\le 2^{-160k},
\end{equation}
since $k\le2^k$, $e<4$ and $k+34(k-1)-200k<-160k$.

\subsection{When the first index suffices}
Suppose $j\le2^{30}$. For $1\le i\le m$ we have
$D_i/e_i\le k(j+1)/(k-1)<2^{32}$. Thus $H_i\le2^{-160ki}$.
By~\eqref{basic} the maximum is attained at $0$ and $H_0>0.99$.
Each colour has a set with nonnegative offsets. Indeed, otherwise
some $\F_\gamma$ is contained in
$\{p_0\le-1\}\cup\bigcup_{i=1}^m B_i$. The event $p_0=0$ requires
exactly $Q_0$ points in $[D_0]$, including $D_0$, so
$\mu(p_0=0)=H_0Q_0/D_0$. Hence
\[
 1\le\mu(\F_\gamma)
 \le\mu(B_0)-H_0\frac{Q_0}{D_0}+\sum_{i=1}^m\mu(B_i)
 \le 1-\frac{H_0}{k}+\sum_{i\ge1}2\cdot2^{-160ki}<1 .
\]
A set with no hit has positive offsets, so its colour could take the
last position in every block. Choosing a set with nonnegative offsets
in each other colour would then give a matching.
Consequently, with $a=0$,
\begin{equation}\label{smallj}
        \mu(\F_\gamma\setminus B_a)\le\sum_{i\ge1}2\cdot2^{-160ki}
                   \qquad (\gamma\in[k]).
\end{equation}
We finish this case together with the next in Section~\ref{sec:last}.

\subsection{Two initial segments for large first index}
For the next two subsections suppose $j>2^{30}$. Set
$\theta=2^{-30}$ and $\tau_i=e_i/D_i$. Then $\tau_0\le\theta$.
We keep this notation in the large-$j$ case of Section~\ref{sec:last}.
We must control both a single very negative offset and a pair of
small offsets at widely separated indices.

\begin{lemma}\label{twopoint}
Assume $d\ge L+\Lambda m$ with~\eqref{small} and $j>2^{30}$. For $0\le h\le m$ in
\eqref{onepoint} and $0\le i<i+b\le m$ in~\eqref{twop}, the following
bounds hold for integer thresholds.
\begin{align}
 \mu(p_h\le-w)&\le 2(2\theta)^w &&(w\ge0),\label{onepoint}\\
 \mu(p_i\le u,\ p_{i+b}\le v)&\le 2^{-10b}
     &&(b\ge1,\ 0\le u,v\le(k-1)b/2).\label{twop}
\end{align}
Moreover $H_h<0.01$ whenever $\tau_h>\theta$.
\end{lemma}
\begin{proof}
First suppose $\tau_h\le\theta$. For~\eqref{onepoint} we may
assume $w\le e_h$, since otherwise the event is empty. The event requires
at least $Q_h$ points in $[D_h-w]$. The first
shortening bound of Section~\ref{sec:counts} gives a factor at most
$\tau_h^w$. Applying the same term ratio as in~\eqref{basic} and
restoring $w$ tail positions by~\eqref{restore} gives
\[
 \mu(p_h\le-w)\le(1+10k/\Lambda)H_h\theta^w e^{2w/\Lambda}
 \le 2(2\theta)^w .
\]

For~\eqref{twop} let $h=i+b$. We compare our count with the
number of sets having exactly $Q_h$ points in $[D_h]$,
\[
          B_*H_h=\binom{D_h}{Q_h}\binom{d-D_h}{m-h}.
\]
Fix $s_{Q_i}=D_i+u-z$ for a feasible integer $z\ge0$.
To count the first $Q_i$ points, drop the requirement to take the
last point of $[s_{Q_i}]$. Append the same $b$ new points to every
choice $T$ by the injection
\[
 T\longmapsto T\cup\{s_{Q_i}+1,\ldots,s_{Q_i}+b\},
 \qquad T\in\binom{[s_{Q_i}]}{Q_i}.
\]
Since $D_h-(s_{Q_i}+b)=(k-1)b-u+z$, shortening gives
\[
 \frac{\binom{D_i+u-z}{Q_i}}{\binom{D_h}{Q_h}}
 \le \frac{\binom{D_i+u-z+b}{Q_h}}{\binom{D_h}{Q_h}}
 \le \theta^{(k-1)b-u+z}.
\]
Here we used $e_h/D_h\le\theta$. The appended points serve only to
compare binomial coefficients.

The actual next $b$ points belong to $(s_{Q_i},D_h+v]$, giving at
most $2^{kb+v-u+z}$ choices. Allow all $m-h$ remaining points
anywhere after $s_{Q_i}$, even in positions already counted for the
$b$ points. Since $D_h-s_{Q_i}=kb-u+z$, \eqref{restore} gives
\[
 \frac{\binom{d-s_{Q_i}}{m-h}}{\binom{d-D_h}{m-h}}
 \le e^{2(kb-u+z)/\Lambda}\le 2^{kb-u+z}.
\]
Combining the three counts and dividing by $B_*$ gives, for this $z$,
\[
 H_h\theta^{(k-1)b-u+z}\,2^{kb+v-u+z}\,2^{kb-u+z}
 \le 2^{3kb}\theta^{(k-1)b/2}(4\theta)^z,
\]
since $H_h\le1$ and $0\le u,v\le(k-1)b/2$. Summing over $z\ge0$
gives
\[
   \frac{2^{3kb}\theta^{(k-1)b/2}}{1-4\theta}\le 2^{-10b},
\]
since $3k-15(k-1)\le-21$.

If $\tau_h>\theta$, then $h\ge1$. For $\floor{h/2}<i\le h$
we have $e_i\ge e_h/2$, and hence $D_i/e_i<2/\theta$.
By~\eqref{decay},
\[
                    H_h\le 2^{-80kh} .
\]
In particular $H_h<0.01$. For $0\le w\le e_h<k(h+1)$ this proves
\eqref{onepoint} by~\eqref{basic}, since
$80h\ge29(h+1)$ for every $h\ge1$.
For $w>e_h$ the event is empty. For~\eqref{twop} it suffices to bound
\[
       \mu(p_h\le kh)\le H_h\theta^{-kh}e^{2e_h/\Lambda}
                         \le 2^{-49kh}.
\]
Indeed, choose the first $Q_h$ points in $[D_h+kh]$, gaining at most
$1/\theta$ per extra position. The remaining points may be chosen
among $d-Q_h$ positions, giving the factor from~\eqref{restore}.
Use $e_h<2kh$ and $e^{2e_h/\Lambda}\le2^{kh}$ in the last inequality.
Since $v\le kh$ and $b\le h$, this suffices.
\end{proof}

\subsection{Finding a common index}
The common zero could depend on the chosen sets. To fix its
location we seek one set per colour with nonnegative offsets and
a unique zero. These zeros must agree, since otherwise we could
fill the last position of every block.

First allow each colour its own centre and an error.
Call $S$ \emph{admissible} if $p_i(S)\ge-i$ for all $0\le i\le m$.
This prevents $k-1$ such sets from overloading a prefix on their
own. By~\eqref{onepoint} the normalized count of excluded sets is at
most $\sum_{i\ge0}2(2\theta)^{i+1}<10^{-7}$.

For a trial centre $a$ we want $p_i(S)\ge\floor{|i-a|/4}$ at every
index. Measure the error by the largest shortfall. We can choose
both the set and its centre separately in each colour, so we first
minimize this error within each colour. Our goal is to show that
even the largest of these minima is zero. Put
\[
 b=\max_{\gamma\in[k]}
   \min_{\substack{S\in\F_\gamma\ \mathrm{admissible}\\a\in\{0,\ldots,m\}}}
   \max_{0\le i\le m}\big(\floor{|i-a|/4}-p_i(S)\big)_+ .
\]
If $b>0$, leave a colour attaining $b$ free. In the other colours
we can achieve error at most $b$, but every admissible set in the
free colour must fall short by at least $b$ somewhere for every
trial centre. We use the overload to limit the trial centres
and show that too few sets have such a shortfall to fill the free
colour. Near the centre we use~\eqref{onepoint}. Farther away we
use~\eqref{twop}, writing $\ell$ for the gap between indices.

\smallskip
\noindent\emph{Locating the overload.}
Fix minimizing choices and their centres in $k-1$ colours.
The last index counted in the free colour at an overloaded prefix
will serve as a trial centre. We bound the number of such indices
independently of $m$.

Let $X$ be any member of the free colour. Choose any integer
$1\le z<k(m+1)$ for which more than $z$ remaining entries
in~\eqref{relative} are at most $z$. In each colour let $Y$ count
these entries and put $\Delta=kY-z$. Then $\sum\Delta\ge k$.
If $Y>0$, the last counted entry gives
\[
    kY-1+p_{Y-1}\le z,\qquad \Delta\le1-p_{Y-1}.
\]
For an admissible set, $p_{Y-1}\ge1-Y$ when $Y>0$. Thus
$(k-1)Y\le z$, also true for $Y=0$. Summing over the fixed
colours gives $\sum_{\mathrm{fixed}}Y\le z$, so $Y_X>0$. Put
\[
                    i=Y_X-1,\qquad w=(-p_i(X))_+ .
\]
For each fixed choice with centre $a$ let $\sigma=1+b-\Delta$.
Then
\[
 \sigma=
 1+b+z\quad(Y=0),\qquad
 \sigma\ge b+p_{Y-1}\ge\floor{|Y-1-a|/4}\quad(Y>0).
\]
Since the total of the $\Delta$'s is at least $k$,
\[
 0\le\sum_{\mathrm{fixed}}\sigma
 \le(k-1)(1+b)-(k-\Delta_X)=(k-1)b+\Delta_X-1 .
\]
Together with the bound on the last entry of $X$ this gives
\begin{equation}\label{locate}
 1-(k-1)b\le\Delta_X\le1-p_i(X)\le1+w,\qquad
             \sum_{\mathrm{fixed}}\sigma\le(k-1)b+w .
\end{equation}

\smallskip
\noindent\textbf{Claim.} \emph{With these fixed choices, for any $W\ge0$
at most $50(b+W+1)$ indices $i$ arise from all $X$ and all overloaded
prefixes with $w\le W$.}
If $z\le2(b+w)$ then $i<z$ by~\eqref{relative}. Otherwise, by
\eqref{locate}, at least half of the fixed sets have
$\sigma\le2(b+w)<z$. Each of these has $Y>0$ and
$1-b-2w\le\Delta\le1+b$. Hence
\[
 \begin{aligned}
 k|Y-Y_X|&=|\Delta-\Delta_X|\le\max\{kb,b+3w\}\le k(b+w),\\
 |i-a|&\le|Y_X-Y|+|Y-1-a|
       \le b+w+4(\sigma+1)\le9(b+W)+4 .
 \end{aligned}
\]
Draw an interval of radius $9(b+W)+4$ about the centre of each
fixed colour, counting coincident intervals with multiplicity.
Each index from a long prefix lies in at least half the intervals,
though the covering colours may vary. Counting incidences gives
\[
 \frac{k-1}{2}\,\#\{\text{indices from long prefixes}\}
 \le(k-1)\big(18(b+W)+9\big).
\]
Short prefixes add at most $\ceil{2(b+W)}$ indices. This proves
the claim without requiring $X$ to be admissible.

\smallskip
\noindent\emph{The largest minimum is zero.}
Suppose $b\ge1$ and take $X$ admissible from a colour attaining $b$,
fixing the others as above. For $w\ge b/2$ the normalized count is at
most
\[
                \sum_{w\ge1}100(3w+1)(2\theta)^w<10^{-5}
\]
by~\eqref{onepoint} and the claim, since $b\le2w$ in this sum.

For $w<b/2$ the claim gives at most $125b$ indices $i$. Use $i$
as a trial centre for $X$. Since the minimum in this colour is $b$,
some $h$ satisfies $p_h(X)\le\floor{\ell/4}-b$, where $\ell=|h-i|$.
The two bounds of Lemma~\ref{twopoint} apply as follows.
\begin{itemize}
 \item If $\ell\le2b$ then $p_h(X)\le-\ceil{b/2}$. By~\eqref{onepoint}
 the normalized count is at most
 \[
   250b(4b+1)(2\theta)^{\ceil{b/2}}<10^{-4}.
 \]
 Grouping consecutive odd and even values shows that the bound is
 largest at $b=2$.
 \item If $\ell>2b$, then $p_i(X)\le(k-1)b$ by~\eqref{locate} and
 $p_h(X)\le\floor{\ell/4}$. Both thresholds are at most
 $(k-1)\ell/2$. Apply~\eqref{twop} in increasing index order,
 with at most two choices of $h$ for each $i,\ell$. The normalized
 count is at most $250b\sum_{\ell>2b}2^{-10\ell}<10^{-5}$.
\end{itemize}
These bounds cannot cover the admissible members of this colour,
whose normalized count exceeds $1-10^{-7}$. Thus $b=0$.

\smallskip
\noindent\emph{Aligning the centres.}
Even for $b=0$, the floor allows zeros up to three places from
the centre. Once we find $p_i(X)=0$, we shall require
$p_h(X)\ge |h-i|$ for every $h$. This makes $i$ the unique zero
and ensures that $X$ itself attains error zero with centre $i$.
We can therefore fix these new choices and still use~\eqref{locate}
when testing an arbitrary member of another colour.
Leave any colour free, keeping minimizing choices in the others.
As before, the normalized count for $w\ge1$ is less than $10^{-5}$.
For $w=0$ we have $p_i(X)=0$ by~\eqref{locate}, with at most 50
possible $i$. Unless $p_h(X)\ge |h-i|$ for all $h$, a second index
satisfies $p_h(X)\le |h-i|-1$. By~\eqref{twop} this costs at most
$100\sum_{\ell\ge1}2^{-10\ell}<0.1$. Hence in each colour there is
a set with
\[
                   p_i=0,\qquad p_h\ge|h-i|\quad(0\le h\le m).
\]
Choose one such set per colour. If their unique zeros differed,
each block would have a colour able to take the last position,
giving a matching. Thus the zeros agree, say at $a$.

\smallskip
\noindent\emph{All members of the free colour.}
Having fixed $a$, we now test an arbitrary set $X$ of any one
colour. Keep the stronger choices above in the other $k-1$ colours.
They are admissible and attain the minimum zero, so~\eqref{locate}
applies whether or not $X$ is admissible. As before, the normalized
count with $w\ge1$ is less than $10^{-5}$.

If $w=0$, \eqref{locate} gives $\Delta_X=1$ and
$\sum_{\mathrm{fixed}}\sigma=0$. Thus $\Delta=1$ in every colour.
All the $Y$'s equal $(z+1)/k$, so the last index counted is the
same $i$ in every colour. For each fixed choice we have
$0\le|i-a|\le p_i\le1-\Delta=0$. Hence $i=a$, and
$0\le p_a(X)\le1-\Delta_X=0$ as well. We conclude that
\begin{equation}\label{largej}
 \mu(\F_\gamma\setminus B_a)<10^{-5}\quad(\gamma\in[k]),\qquad
                 H_a>0.99,\qquad \tau_a\le\theta,
\end{equation}
where the last two assertions use~\eqref{basic} and
Lemma~\ref{twopoint}.

\newpage
\subsection{Using the last available position}\label{sec:last}
In both~\eqref{smallj} and~\eqref{largej} we have an index $a$ with
$H_a>0.99$. Suppose
$\delta=\max_{\gamma\in[k]}\mu(\F_\gamma\setminus B_a)>0$.
We will choose a set outside $B_a$ in a colour attaining $\delta$,
and one inside $B_a$ in every other colour. For the latter choices,
$\mu(B_a)\le1\le\mu(\F_\gamma)$ gives
\[
 \mu(B_a\setminus\F_\gamma)
 \le\mu(\F_\gamma\setminus B_a)\le\delta\qquad(\gamma\in[k]).
\]

For an integer $0\le u\le m-a$ consider the requirements
\begin{equation}\label{inside2}
       p_a=0,\qquad p_{a-h}\ge h\ (1\le h\le a),\qquad
       p_{a+h}\ge h+u\ (1\le h\le m-a).
\end{equation}
Their normalized count is at least
\[
   \begin{cases}
    (0.9/k)(1-2/\Lambda)^u &\text{if } j\le2^{30},\\
    0.9(1-2/\Lambda)^u &\text{if } j>2^{30}.
   \end{cases}
\]
Indeed, among sets counted by $H_a$ the chance of taking $D_a$ is
$Q_a/D_a\ge1/k$. In the first case $a=0$. In the second this
probability is at least $1-\theta$, and we must also check the
earlier indices. For $1\le h\le a$,
\[
 p_{a-h}<h\quad\Longrightarrow\quad
 s_{Q_a-h}<D_a-(k-1)h
 \quad\Longrightarrow\quad |S\cap[D_a-(k-1)h,D_a]|\le h .
\]
Of the $(k-1)h+1$ positions in the closed interval at least
$(k-2)h+1$ are missed. By~\eqref{largej} the vacant fraction is
$\tau_a\le\theta$. Summing over the possible missed positions
bounds the probability of any such failure by
\[
 \sum_{h\ge1}2^{(k-1)h+1}\theta^{(k-2)h+1}<10^{-6}.
\]
In either case leave the next $u$ positions after $D_a$ empty at
cost a factor at least $(1-2/\Lambda)^u$. The chance of selecting
at least $h$ points among the next $(k+1)h$ for some $1\le h\le m-a$
is then at most $\sum_{h\ge1}(2e(k+1)/\Lambda)^h<10^{-6}$.
This proves the count.

Fix $u$ temporarily. Suppose we have an outside set $X$ in a colour
attaining $\delta$ and sets satisfying~\eqref{inside2} in the other
colours. We derive a necessary condition involving only $X$ and $u$.

After the first $k(j-1)$ positions, give the next $a$ to the entries
of $X$ indexed $0,\ldots,a-1$, as permitted by~\eqref{relative}.
For $i=0,\ldots,a$ in turn give one position to each of the other
$k-1$ colours. The last position of this block is
\[
        k(j-1)+a+(i+1)(k-1)=D_i+a-i,
\]
allowed by~\eqref{inside2}. This uses exactly $[D_a]$. The outside
set has one more entry left than each inside set.
\[
\renewcommand{\arraystretch}{1.17}
\begin{array}{c|c|c}
  &\text{indices assigned in }(k(j-1),D_a]
  &\text{remaining indices}\\ \hline
 X & 0,\ldots,a-1 & a,\ldots,m\\
 \text{each inside set} & 0,\ldots,a & a+1,\ldots,m
\end{array}
\]
Here $0,\ldots,a-1$ is empty for $a=0$ and $a+1,\ldots,m$ is
empty for $a=m$. All remaining entries exceed $D_a$ since $p_a(X)>0$
and~\eqref{inside2} holds. By the ordering argument, for some
positive integer $z$ at least $z+1$ entries lie in $(D_a,D_a+z]$.
Each inside set contributes at most
$\max\{0,\floor{(z-u)/(k+1)}\}$, since its entry at $a+h$ is at
least $D_a+(k+1)h+u$ for $h\ge1$.

If $z\le u$, only $X$ can contribute, at most $z$ times. Thus
$z>u$. The inside sets alone contribute less than $z$, so $X$
contributes some $h+1\le z$ entries, the last with index $a+h$.
Hence
\[
  z+1\le h+1+(k-1)\frac{z-u}{k+1},\qquad
  2z\le(k+1)h-(k-1)u .
\]
Now $z\ge h+1$ gives $(k-1)(h-u)\ge2$, and the last entry of $X$
counted here satisfies $kh+p_{a+h}(X)\le z$. Thus
\[
 h\ge u+1,\qquad p_{a+h}(X)\le z-kh\le-(k-1)(h+u)/2 .
\]
For each $u$, the normalized count of outside sets satisfying these
conditions for some $h$ is at most
\[
 T_u=
 \begin{cases}
 \displaystyle\sum_{h=u+1}^{m-a}2\cdot2^{-160kh}&\text{if } j\le2^{30},\\[3pt]
 \displaystyle\sum_{h=u+1}^{m-a}2(2\theta)^{h+u}&\text{if } j>2^{30}.
 \end{cases}
\]
For small $j$ use $a=0$ and iterate~\eqref{decay} from $H_0\le1$,
then apply~\eqref{basic}. For large $j$ use~\eqref{onepoint} with
the integer threshold $h+u$, since $(k-1)/2\ge1$.

Choose the least $u$ with $T_u<\delta$, possible since $T_{m-a}=0$.
The lower bound for sets satisfying~\eqref{inside2} exceeds $\delta$
when $u=0$ by~\eqref{smallj} or~\eqref{largej}. For $u\ge1$,
\[
 \delta\le T_{u-1}\le
 \begin{cases}
  4\cdot2^{-160ku} < (0.9/k)(1-2/\Lambda)^u & (j\le2^{30}),\\
  4(2\theta)^{2u-1} < 0.9(1-2/\Lambda)^u & (j>2^{30}).
 \end{cases}
\]
Both strict inequalities hold at $u=1$ and persist by ratios since
$1-2/\Lambda>1/2$. Thus we can choose all the inside sets.
But $T_u<\delta$ leaves an outside set avoiding the necessary
condition for overload. Sorting the remaining entries now gives
a rainbow matching, a contradiction.

Every shifted family therefore equals $B_a$ in the local numbering
and has size $B_*$. In the original numbering the maximizing index
is $j+a$. Lemma~\ref{undo} gives a common copy of $\B_{j+a}(U)$
for the original families.

Combining the two ranges of $k$ with the boundary cases yields
$B_*\le M(d)\le R(d)\le B_*$. For a positive maximum we have proved
the common-family assertion for all colours. Taking $k$ copies of a
single extremal family gives the same classification for $M(d)$.
This completes the proof of Theorem~\ref{main}.

\section*{Acknowledgement}
OpenAI's ChatGPT was used extensively in developing the proofs,
checking the arguments and preparing the manuscript.

\end{document}